\documentclass[11pt,a4paper]{article}
\usepackage[margin=28mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{microtype}
\usepackage{mathtools,amssymb,amsthm}
\usepackage{newpxtext,newpxmath}
\usepackage{mathrsfs}
\usepackage{tikz-cd,enumitem}
\usepackage{xcolor}
\definecolor{paperlink}{RGB}{0,0,114}
\usepackage{hyperref}
\hypersetup{colorlinks=true,linktoc=all,linkcolor=paperlink,citecolor=paperlink,urlcolor=paperlink,pdftitle={Isomorphism Loci and Coherence in Equivalence Extension},pdfauthor={Zhenyu Sun},pdfstartview=Fit}
\usepackage{titling,titlesec}
\pretitle{\begin{center}\LARGE}
\posttitle{\par\end{center}\vspace{0.3em}}
\preauthor{\begin{center}\normalsize}
\postauthor{\par\end{center}}
\predate{}\postdate{}
\titleformat{\section}{\large\bfseries}{\thesection}{0.65em}{}
\titleformat{\subsection}{\normalsize\bfseries}{\thesubsection}{0.65em}{}
\titlespacing*{\section}{0pt}{2.1ex plus .6ex minus .2ex}{1ex plus .2ex}
\titlespacing*{\subsection}{0pt}{1.7ex plus .4ex minus .2ex}{.7ex plus .2ex}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{hypothesis}[theorem]{Hypothesis}
\newtheorem{construction}[theorem]{Construction}
\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\E}{\mathcal E}

\newcommand{\Cof}{\mathsf{Cof}}
\newcommand{\TC}{\mathsf{TCof}}
\newcommand{\Fib}{\mathsf{Fib}}
\newcommand{\TF}{\mathsf{TFib}}
\newcommand{\W}{\mathcal W}
\newcommand{\id}{\mathrm{id}}
\DeclareMathOperator{\Hom}{Hom}
\DeclareMathOperator{\Ext}{Ext}
\DeclareMathOperator{\IsoLoc}{Iso}
\DeclareMathOperator{\Loc}{Loc}
\DeclareMathOperator{\Comp}{Comp}

\newcommand{\Set}{\mathbf{Set}}

\setlist[enumerate]{label=\textup{(\roman*)},leftmargin=2.6em}
\setlist[itemize]{leftmargin=1.8em}
\title{Isomorphism Loci and Coherence\\in Equivalence Extension}
\author{Zhenyu Sun}
\date{}
\begin{document}
\maketitle
\begin{abstract}
We study the restriction data carried by dependent-product extension along a monomorphism. In a locally cartesian closed category, the extended map is an isomorphism after a change of base if and only if the input map is an isomorphism on the restricted base. In a topos, its isomorphism locus is therefore the universal quantification of the input locus. A terminal characterization gives coherent comparisons for base change and successive extension, together with formulas for intersections and unions. Under explicit homotopical, cartesian, and universe hypotheses, this construction gives equivalence extension and preserves the boundary identifications used to prove fibrancy of a universe. Graph comparisons and strict fillers of a fixed universe boundary are represented by trivially fibrant objects. A single realignment over the comparison object induces a weak equivalence between these parameter objects, and both admit extensions of every finite cubical boundary. A finite-groupoid example shows that graph comparisons cannot be selected naturally under all isomorphisms of unstructured input.
\end{abstract}
\begin{center}
\begin{minipage}{0.9\textwidth}
\end{minipage}
\end{center}
{\small\tableofcontents}
\clearpage

\section{Introduction}

Let $k:X'\hookrightarrow X$ be a monomorphism, let $q:B\to X$ be a family, and write $B'=X'\times_X B$. A map $e:A'\to B'$ can be extended to a map with codomain $B$ by taking the dependent product along the induced monomorphism $b:B'\hookrightarrow B$:
\begin{equation}\label{intro:extension}
 w=\Pi_b(e):A\longrightarrow B.
\end{equation}
The restriction $b^*w$ is canonically isomorphic to $e$. Under suitable homotopical assumptions, if $A'\to X'$ and $B\to X$ are fibrations and $e$ is a relative equivalence, then $A\to X$ is a fibration and $w$ is a relative equivalence. This is the dependent-product construction underlying the equivalence extension property.

The construction is especially useful when a second restriction has to be preserved. In the proof of fibrancy of a cubical universe, the first restriction is a boundary cylinder and the second is a graph. Their intersection carries a specified isomorphism. A weak equivalence on the second restriction would not solve the classification problem: the specified family must be recovered there by an actual isomorphism. The interaction of these two restrictions is the starting point of this paper.

The restriction criterion is exact. For an arbitrary map $s:T\to X$, let $s':T\times_X X'\to X'$ be its pullback. Then Theorem~\ref{rel:exact} gives
\begin{equation}\label{intro:exact}
 s^*\Ext_k(e)\text{ is an isomorphism}
 \quad\Longleftrightarrow\quad
 (s')^*e\text{ is an isomorphism}.
\end{equation}
Here $\Ext_k(e)$ denotes \eqref{intro:extension}, regarded as a map over $X$ with fixed codomain $B$. The counit of $b^*\dashv\Pi_b$ identifies the restricted map with the input. Remark~\ref{rel:specified-target} explains how the same counit retains a compatible identification with another specified representative of the target family. In an elementary topos, the parameters on which a map is an isomorphism form a subobject, and \eqref{intro:exact} becomes
\begin{equation}\label{intro:locus}
 \IsoLoc_X(\Ext_k(e))=\forall_k\IsoLoc_{X'}(e).
\end{equation}
Viewing $X'$ and the original locus $R$ as subobjects of $X$, the right side is the Heyting implication $X'\Rightarrow R$ (Theorem~\ref{rel:locus-formula}). Thus the construction determines all isomorphism restrictions at once, including compatible identifications inherited from $e$.

Coherence follows from a terminal characterization. The dependent-product extension is terminal among objects equipped with an identification of their restriction with $e$. Among these objects it is characterized, up to a unique identification-preserving isomorphism, by invertibility of the unit to $\Pi_b b^*$. This determines the comparisons for base change and successive extension, including their unit, associativity, and mixed laws (Section~\ref{coh:section}). For subobjects $V,W\hookrightarrow B$ in a topos, the corresponding locality functors satisfy
\[
 \Loc_V\Loc_W\cong\Loc_{V\cap W}\cong\Loc_W\Loc_V,
 \qquad
 \Loc_{V\cup W}P\cong
 \Loc_VP\times_{\Loc_{V\cap W}P}\Loc_WP.
\]
Section~\ref{cat:lattice-section} proves these formulas and the corresponding gluing formula for different families on overlapping domains.

The homotopical application begins with a choice of comparison. Under the assumptions of Section~\ref{hom:section}, two fibrations over a common base that receive trivial cofibrations from a common object admit a comparison, and every such comparison is a relative homotopy equivalence. With the cartesian assumptions of Section~\ref{cmp:section}, these comparisons are represented by an object $Q$ with $Q\to1$ a trivial fibration. Applying \eqref{intro:extension} to the universal comparison and then realigning once over $Q$ produces a family of strict universe fillers compatible with specialization. The object $H_\chi$ of all strict fillers of the fixed boundary classifier $\chi$ is also trivially fibrant, and the constructed family induces a weak equivalence $Q\to H_\chi$ (Theorems~\ref{uni:parameter} and \ref{uni:all-fillers}). Every finite cubical boundary of strict fillers therefore extends, including those arising from different comparison and realignment choices. These are statements about maps into the universe with fixed boundary value.

Trivial fibrancy of the parameter objects does not provide a natural point. In Proposition~\ref{ex:graph-choice}, an automorphism of finite-groupoid graph data has no fixed comparison. This rules out a selector natural under all isomorphisms of the unstructured data, while leaving the coherence of the specified dependent-product extension intact.

\subsection*{Relation to previous work}

The equivalence extension property is closely related to the gluing constructions of cubical type theory \cite[\S6]{CCHM2018}. Shulman's condition $(4')$ gives an earlier equivalence-extension formulation in presheaf models \cite{Shulman2015}. Sattler gave a general categorical treatment and used it to construct model structures \cite{Sattler2017}. Awodey's proof of fibrancy of the universe uses graph comparison, dependent-product extension, Beck--Chevalley, and realignment \cite[Propositions 116 and 120]{Awodey2023}; the monograph \cite{Awodey2026} provides the published account. The homotopical extension argument is also available in the general framework of cylindrical premodel categories \cite[Theorem 3.3.3]{ACCRS2026}. We include its proof in terms of a local unit square to specify the hypotheses used here.

Dependent products, their canonical base-change comparisons, and localization at a subterminal object are standard categorical constructions; see \cite{Johnstone2002}. Our treatment organizes them around prescribed relative identifications, the exact locus formula \eqref{intro:locus}, and the distinction between coherent extension and comparison selection. Fibrancy of the universe is an application of these results. Realignment is used in its cartesian-square form, as in Shulman's condition $(2')$ \cite{Shulman2015}; universes of small maps satisfying realignment in Grothendieck topoi are constructed in \cite[Corollary~4.3.3]{GSS2026}. Strict substitution for structured type-theoretic operations is addressed by the local-universes construction \cite{LumsdaineWarren2015}; the symmetry obstruction in the present paper concerns unstructured input diagrams and does not contradict such coherence results.

\subsection*{Conventions}

Composition is written from right to left. A family over $X$ is an object of the slice $\E/X$. For $f:Y\to X$, the functors $f^*$ and $\Pi_f$ denote pullback and its right adjoint. Pullbacks and right adjoints are chosen once. Equalities involving their composites are interpreted through the specified canonical comparison isomorphisms unless strict equality is explicitly asserted. A specified identification is always part of the data. We use the word small only for an explicitly stated pullback-stable class of families or for a specified cardinal bound.

\section{Dependent products and normalized extensions}\label{cat:section}

Let $\E$ be a locally cartesian closed category. We choose pullbacks and
right adjoints to the pullback functors, and retain the canonical comparison
isomorphisms between successive pullbacks. For a map $b:B'\to B$, write
\[
  b^*:\E/B\longrightarrow\E/B',\qquad
  \Pi_b:\E/B'\longrightarrow\E/B,
  \qquad b^*\dashv\Pi_b.
\]
An object $e:E'\to B'$ of a slice is identified with its structure map when
it occurs as an argument of $\Pi_b$. The terminal object of $\E/B$ is
$\id_B:B\to B$. Accordingly, an object of this slice is terminal precisely
when its structure map is an isomorphism. All the constructions in this
section concern the underlying categories of families.

\begin{lemma}[Restriction of a dependent product]\label{cat:counit}
If $b:B'\hookrightarrow B$ is a monomorphism, the counit
\[
  \varepsilon_e:b^*\Pi_b(e)\longrightarrow e
\]
is an isomorphism for every $e\in\E/B'$. Consequently $\Pi_b$ is fully
faithful and preserves terminal objects.
\end{lemma}

\begin{proof}
Let $\Sigma_b:\E/B'\to\E/B$ denote composition with $b$. Since $b$ is
monic, the canonical map $b^*\Sigma_b(T)\to T$ is an isomorphism. For any
$T\in\E/B'$, the two adjunctions give natural bijections
\begin{align*}
 \Hom_{B'}(T,b^*\Pi_b e)
 &\cong\Hom_B(\Sigma_bT,\Pi_be)\\
 &\cong\Hom_{B'}(b^*\Sigma_bT,e)
 \cong\Hom_{B'}(T,e).
\end{align*}
These bijections are induced by composition with the counit. Yoneda's
lemma proves that $\varepsilon_e$ is invertible. The full faithfulness is
the standard counit criterion, and terminal-object preservation follows
because $\Pi_b$ is a right adjoint.
\end{proof}

For a fixed monomorphism $b:B'\hookrightarrow B$, put
\[
  \Loc_b=\Pi_b b^*:\E/B\longrightarrow\E/B,
  \qquad \eta^b:\id\longrightarrow\Loc_b.
\]
Call $F\in\E/B$ \emph{$b$-local} when $\eta^b_F$ is an isomorphism.
This is the usual locality associated with restriction to a subobject;
it records exactly which families are determined by dependent-product
extension of their restrictions.

\begin{proposition}[Locality and uniqueness]\label{cat:locality}
The following statements hold.
\begin{enumerate}
 \item An object is $b$-local if and only if it is isomorphic to
       $\Pi_b(e)$ for some $e\in\E/B'$.
 \item The functor $\Loc_b$ is left exact and idempotent. It is a
       reflector onto the full subcategory of $b$-local objects.
 \item If $F,G$ are $b$-local, restriction induces a bijection
       \[
       \Hom_B(F,G)\xrightarrow{\cong}
       \Hom_{B'}(b^*F,b^*G).
       \]
 \item Given a $b$-local object $F$ and an isomorphism
       $\rho:b^*F\xrightarrow{\cong}e$, there is a unique isomorphism
       $\bar\rho:F\xrightarrow{\cong}\Pi_b(e)$ such that
       $\varepsilon_e b^*\bar\rho=\rho$.
\end{enumerate}
\end{proposition}

\begin{proof}
The triangle identity and Lemma~\ref{cat:counit} imply that
$\eta^b_{\Pi_be}$ is invertible. Conversely, if $\eta^b_F$ is invertible,
it exhibits $F$ as $\Pi_b(b^*F)$. Both $b^*$ and $\Pi_b$ preserve finite
limits, and the multiplication
\[
 \Pi_bb^*\Pi_bb^*\xrightarrow{\Pi_b\varepsilon b^*}\Pi_bb^*
\]
is an isomorphism. The adjunction identifies maps from $F$ to a local
object $\Pi_b(e)$ with maps from $b^*F$ to $e$; this proves the reflector
assertion. For local $G$, the same adjunction identifies
$\Hom_B(F,G)$ with $\Hom_{B'}(b^*F,b^*G)$, proving the third assertion.
Finally, the required map is
\[
  \bar\rho=\Pi_b(\rho)\,\eta^b_F.
\]
It is invertible, and the counit and triangle identities give its stated
restriction. The third assertion proves uniqueness.
\end{proof}

\begin{definition}[Normalized relative extension]\label{cat:extension}
Let $k:X'\hookrightarrow X$ be a monomorphism and $q:B\to X$ a map. Form
\[
 B'=X'\times_XB,\qquad b:B'\hookrightarrow B,
 \qquad q':B'\to X'.
\]
For an object $e:E'\to B'$ define its \emph{normalized relative extension}
by
\[
 \Ext_{k,q}(e)=\Pi_b(e)=
       (w:E\longrightarrow B).
\]
The associated family over $X$ is $p=qw:E\to X$. Its specified
restriction is the counit isomorphism $b^*w\cong e$.
\end{definition}

\begin{corollary}[Characterization of the extension]\label{cat:characterization}\label{cat:rigidity}
The pair consisting of $\Ext_{k,q}(e)$ and its counit restriction is the
unique $b$-local extension of $e$, up to a unique isomorphism preserving
the restriction. Moreover, for $e,d\in\E/B'$ there is a natural bijection
\[
 \Hom_B(\Ext_{k,q}(e),\Ext_{k,q}(d))
 \cong\Hom_{B'}(e,d).
\]
Thus maps, isomorphisms, and automorphisms of the input extend uniquely
between the normalized extensions.
\end{corollary}

\begin{proof}
Apply Proposition~\ref{cat:locality} to $b$ and use the two counit
isomorphisms. Invertibility is preserved by $\Pi_b$ and reflected by
restriction, so the assertion also applies to isomorphisms and
automorphisms.
\end{proof}

\begin{proposition}[Terminal extension]\label{cat:terminal-extension}
Fix $e\in\E/B'$. Let $\mathcal{X}_b(e)$ have as objects the pairs
$(F,\rho)$ with $F\in\E/B$ and
$\rho:b^*F\xrightarrow{\cong}e$, and as morphisms
$(F,\rho)\to(G,\sigma)$ the maps $t:F\to G$ over $B$ satisfying
$\sigma b^*t=\rho$. Then $(\Pi_be,\varepsilon_e)$ is a terminal object
of $\mathcal{X}_b(e)$. Its unique receiving map from $(F,\rho)$ is an
isomorphism precisely when $F$ is $b$-local.
\end{proposition}

\begin{proof}
Adjunction identifies maps $t:F\to\Pi_be$ with maps $b^*F\to e$ by
$t\mapsto\varepsilon_e b^*t$. Thus there is exactly one such $t$ with
transpose $\rho$, namely $\Pi_b(\rho)\eta^b_F$. Since $\rho$ is
invertible, this map is invertible if and only if $\eta^b_F$ is. This is
the defining locality condition.
\end{proof}

\begin{remark}\label{cat:normalization}
For $k=\id_X$, the extension is canonically the input. If $e$ is an
isomorphism, the extension is canonically $\id_B$, with the counit
identifying its restriction with the specified isomorphism $e$.
The normalization concerns the actual arrow to the fixed target $B$. Isomorphisms to the terminal object of a slice are unique; external boundary markings may still involve nontrivial automorphisms, as in Remark~\ref{rel:specified-target}.
\end{remark}

\section{Isomorphism restrictions and their loci}\label{rel:section}

Retain the data of Definition~\ref{cat:extension}. For any map $s:T\to X$,
write
\[
 T'=T\times_XX',\quad k_T:T'\hookrightarrow T,\quad
 B_T=T\times_XB,\quad B'_{T'}=T'\times_{X'}B'.
\]
Let $e_{T'}$ and $w_T$ denote the corresponding pullbacks of $e$ and
$w=\Ext_{k,q}(e)$.

\begin{lemma}[Beck--Chevalley]\label{rel:bc}
There is a canonical isomorphism
\[
  \theta_s:w_T\xrightarrow{\cong}
       \Ext_{k_T,q_T}(e_{T'})
\]
in $\E/B_T$. After restriction to $B'_{T'}$, this isomorphism identifies
the counit restrictions on both sides.
\end{lemma}

\begin{proof}
Consider the pullback square of total spaces
\[
\begin{tikzcd}
 B'_{T'}\arrow[r,"s'_{B}"]\arrow[d,hook,"b_T"']&
 B'\arrow[d,hook,"b"]\\
 B_T\arrow[r,"s_B"']&B.
\end{tikzcd}
\]
For $H\in\E/B_T$, the adjunctions and the pullback square give
\begin{align*}
 \Hom_{B_T}(H,s_B^*\Pi_be)
 &\cong\Hom_B(\Sigma_{s_B}H,\Pi_be)\\
 &\cong\Hom_{B'}(b^*\Sigma_{s_B}H,e)\\
 &\cong\Hom_{B'}(\Sigma_{s'_B}b_T^*H,e)\\
 &\cong\Hom_{B'_{T'}}(b_T^*H,(s'_B)^*e)\\
 &\cong\Hom_{B_T}(H,\Pi_{b_T}(s'_B)^*e).
\end{align*}
The middle isomorphism follows directly by computing the indicated
pullback. Yoneda's lemma gives $\theta_s$. Tracing the identity map through
these adjunctions shows that its restriction, followed by the target
counit, is the pullback of the source counit. This is the asserted
compatibility.
\end{proof}

\begin{theorem}[Exact preservation of isomorphism restrictions]
\label{rel:exact}
For every map $s:T\to X$,
\[
 w_T\text{ is an isomorphism}
       \quad\Longleftrightarrow\quad
       e_{T'}\text{ is an isomorphism}.
\]
If the input restriction is a prescribed isomorphism
$\alpha:e_{T'}\xrightarrow{\cong}\id_{B'_{T'}}$ in the slice, then
$w_T$ has a canonical identification with $\id_{B_T}$ whose restriction
is $\alpha$, after the counit comparison. These identifications are
compatible with every further pullback. In particular the construction
simultaneously preserves any collection of prescribed isomorphism
restrictions inherited from the input arrow $e$.
\end{theorem}

\begin{proof}
By Lemma~\ref{rel:bc}, $w_T$ is canonically
$\Pi_{b_T}(e_{T'})$. If $e_{T'}$ is terminal in its slice, its dependent
product is terminal, so $w_T$ is an isomorphism. Conversely, if $w_T$ is
terminal, then its restriction along $b_T$ is terminal. The counit
identifies that restriction with $e_{T'}$.

For the specified identification, apply $\Pi_{b_T}$ to $\alpha$ and
compose with the canonical terminal-object comparison and $\theta_s$.
The counit naturality square shows that its restriction is $\alpha$.
Further pullback gives another arrow from the same object to the terminal
object in the resulting slice. Such an arrow is unique. Hence the two
ways of obtaining the identification agree, with the canonical pullback
comparisons understood. This also proves compatibility on intersections
of any prescribed restrictions.
\end{proof}

\begin{remark}\label{rel:specified-target}
The map to the terminal object in Theorem~\ref{rel:exact}, when invertible, is the unique such identification in the slice. Independent marking data enter when the restricted family is identified with an externally specified family, as follows.

Suppose a restriction is to be identified with a family $P\to T$ and an
isomorphism $\lambda:P\xrightarrow{\cong}B_T$ is specified. Write
$E'_{T'}$ for the domain of $e_{T'}$, and suppose an isomorphism
$\rho:E'_{T'}\xrightarrow{\cong}P|_{T'}$ is given with
$e_{T'}=\lambda|_{T'}\rho$. Then the resulting identification is
$\lambda^{-1}w_T$, and its restriction is exactly $\rho$ under the
counit. Thus the theorem also retains a specified representative of the
restricted target family. For several such markings the construction
respects every compatibility relation inherited from the input, since
all the markings are obtained from the same restricted arrow $w_T$.
\end{remark}

For the remainder of this section assume that $\E$ is a topos. Its
internal logic provides an exact description of the loci in
Theorem~\ref{rel:exact}. For a family $q:B\to X$ and an arrow $v:E\to B$
over $X$, let $\IsoLoc_X(v)$ denote the subobject of $X$ defined by
\[
 x\in\IsoLoc_X(v)
 \quad\Longleftrightarrow\quad
 \forall b\in B_x\;\exists!a\in E_x\;(v(a)=b).
\]
This definition involves unique existence in the internal logic, and
therefore applies to generalized elements as well as global points.

\begin{lemma}[Representability and stability of the isomorphism locus]
\label{rel:locus-exists}
The subobject $\IsoLoc_X(v)\hookrightarrow X$ exists and satisfies
\[
  s:T\to X\text{ factors through }\IsoLoc_X(v)
  \quad\Longleftrightarrow\quad s^*v\text{ is an isomorphism}.
\]
It is stable under arbitrary base change. In particular it is the largest
subobject of $X$ on which $v$ is an isomorphism.
\end{lemma}

\begin{proof}
We first work over $B$. Write $J=\operatorname{im}(v)\hookrightarrow B$,
let $r:E\times_BE\to B$ be the structure map, and regard the diagonal
$\Delta_v:E\hookrightarrow E\times_BE$ as a subobject. The subobject
\[
  J\cap\forall_r(\Delta_v)\hookrightarrow B
\]
asserts that a fibre is inhabited and has at most one element. Here
$\forall_r$ is the right adjoint to inverse image on subobject lattices;
it exists in a topos. On a pullback of this locus, $v$ is both epimorphic
and monomorphic, hence an isomorphism. Conversely, any pullback on which
$v$ is an isomorphism satisfies these two conditions. This constructs
$\IsoLoc_B(v)$.

Now set
\[
   \IsoLoc_X(v)=\forall_q\bigl(\IsoLoc_B(v)\bigr).
\]
The adjunction for $\forall_q$ says precisely that a test object over $X$
factors through this subobject when its pullback of $v$ is an
isomorphism. More explicitly, images are stable under pullback, diagonal
subobjects pull back to diagonal subobjects, and the right adjoints on
subobjects satisfy Beck--Chevalley. Therefore each displayed construction
commutes with substitution along an arbitrary $s:T\to X$. On $T$, the
condition that the resulting subobject is all of $T$ is equivalent to
$s^*v$ being an isomorphism. This proves the claimed factorization
criterion and stability. Applying the criterion to subobject inclusions
proves maximality.
\end{proof}

\begin{theorem}[Exact locus formula]\label{rel:locus-formula}\label{rel:locus}
Let $R'=\IsoLoc_{X'}(e)\hookrightarrow X'$, where $e$ is viewed as an
arrow between the families $E'\to X'$ and $B'\to X'$. Then
\[
 \IsoLoc_X\bigl(\Ext_{k,q}(e)\bigr)=\forall_k(R').
\]
If $R\hookrightarrow X$ denotes the composite
$R'\hookrightarrow X'\hookrightarrow X$, this can equivalently be written in the Heyting
algebra $\operatorname{Sub}(X)$ as
\[
  \IsoLoc_X\bigl(\Ext_{k,q}(e)\bigr)=(X'\Rightarrow R).
\]
\end{theorem}

\begin{proof}
For a subobject $T\hookrightarrow X$, Lemma~\ref{rel:locus-exists} and
Theorem~\ref{rel:exact} give successive equivalences
\begin{align*}
 T\leq\IsoLoc_X(w)
 &\Longleftrightarrow w_T\text{ is an isomorphism}\\
 &\Longleftrightarrow e_{T\times_XX'}\text{ is an isomorphism}\\
 &\Longleftrightarrow k^*T\leq R'\\
 &\Longleftrightarrow T\leq\forall_k(R').
\end{align*}
Thus the two subobjects are equal. Under the inclusion of
$\operatorname{Sub}(X')$ into $\operatorname{Sub}(X)$, the condition
$k^*T\leq R'$ is $T\cap X'\leq R$. The defining adjunction for Heyting
implication identifies its largest solution with $X'\Rightarrow R$.
\end{proof}

\begin{example}[Boolean and non-Boolean boundaries]\label{rel:boolean}
In a Boolean topos the formula becomes
\[
 \IsoLoc_X(w)=(X\setminus X')\cup R.
\]
In a general topos the Heyting implication is the appropriate operation.
For example, in sheaves on $\mathbb R$, let $X=B=1$ and $q=\id_1$, let $X'$ be the
subterminal corresponding to the open set $(0,1)$, and let $e$ be the
empty family over $X'$. Then $R'=0$ and the extended family is an
isomorphism precisely on the open set
\[
 (-\infty,0)\cup(1,\infty),
\]
which represents $\neg X'=\operatorname{int}(\mathbb R\setminus(0,1))$.
This example concerns the categorical extension and its exact locus.
\end{example}

\section{Base change and successive extension}
\label{coh:section}

The comparison maps above satisfy coherence laws determined by their
restrictions. This gives a direct way to verify all the relevant diagrams
without imposing additional coherence choices on the dependent products.

\begin{theorem}[Coherent change of base]\label{coh:basechange}
For $s:T\to X$, the Beck--Chevalley isomorphisms
\[
 \theta_s:s^*\Ext_{k,q}(e)
      \xrightarrow{\cong}\Ext_{k_T,q_T}(e_{T'})
\]
are natural in $e$. They satisfy the identity and composition laws: the
comparison for $\id_X$ is the canonical identity comparison, and for
$r:S\to T$ the comparison for $sr$ agrees with the composite obtained
by pulling back $\theta_s$ along $r$ and then applying $\theta_r$.
All these comparisons preserve the specified restrictions and the
isomorphisms of Theorem~\ref{rel:exact}.
\end{theorem}

\begin{proof}
The Hom-set construction in Lemma~\ref{rel:bc} is natural in $e$, so
$\theta_s$ is natural. That lemma also identifies $s^*\Ext_{k,q}(e)$ as
a $b_T$-local object, equipped with its counit identification on
$B'_{T'}$. For the identity law, both the Beck--Chevalley map and the
canonical identity comparison restrict to the identity on $e$.
Proposition~\ref{cat:locality}(3) makes them equal.

For composable $r,s$, transport both candidate maps along the canonical
associativity comparisons for pullbacks. They are maps between the same
two $b_S$-local objects in $\E/B_S$. Their restrictions are the same
identity on the twice-reindexed input, by the counit compatibility in
Lemma~\ref{rel:bc}. Restriction is faithful on local objects, so the maps
are equal. The same argument applies to a morphism of inputs. Finally,
the terminal-object identifications in Theorem~\ref{rel:exact} are unique
in their respective slices, and hence are preserved by these
comparisons.
\end{proof}

\begin{theorem}[Successive extension]\label{coh:successive}\label{coh:composition}
Let
\[
 X_0\xrightarrow{k_1}X_1\xrightarrow{k_2}X_2
\]
be monomorphisms, let $q_2:B_2\to X_2$, and put
$B_i=X_i\times_{X_2}B_2$. Denote the induced monomorphisms by
$b_1:B_0\hookrightarrow B_1$ and $b_2:B_1\hookrightarrow B_2$. For
$e\in\E/B_0$ there is a canonical isomorphism
\[
 a_{b_2,b_1,e}:\Pi_{b_2}\Pi_{b_1}(e)
       \xrightarrow{\cong}\Pi_{b_2b_1}(e).
\]
It preserves the specified restriction to $B_0$, is natural in $e$, and
has the following properties.
\begin{enumerate}
 \item Extension along an identity is a two-sided unit.
 \item For three successive monomorphisms, the two composite
       associativity comparisons agree.
 \item Beck--Chevalley commutes with the successive-extension
       comparison under every change of the final base $X_2$.
\end{enumerate}
Consequently every parenthesization of a finite sequence of normalized
extensions has a unique comparison with direct extension, and these
comparisons commute with arbitrary substitution.
\end{theorem}

\begin{proof}
For $H\in\E/B_2$, the adjunctions give
\begin{align*}
 \Hom_{B_2}(H,\Pi_{b_2}\Pi_{b_1}e)
 &\cong\Hom_{B_1}(b_2^*H,\Pi_{b_1}e)\\
 &\cong\Hom_{B_0}(b_1^*b_2^*H,e)\\
 &\cong\Hom_{B_0}((b_2b_1)^*H,e).
\end{align*}
Thus $\Pi_{b_2}\Pi_{b_1}$ and $\Pi_{b_2b_1}$ are right adjoints to the
same pullback functor. The resulting adjunction isomorphism is
$a_{b_2,b_1,e}$. Its counit is the composite of the two counits, so it
preserves the specified restriction and is natural in $e$.

Both its source and target are $(b_2b_1)$-local. For an identity
monomorphism, the canonical unit comparison and the displayed
adjunction comparison have the same restriction, proving the unit law.
For three successive monomorphisms, the two composites are maps between
objects local for the composite monomorphism; both restrict to the
identity on $e$. Proposition~\ref{cat:locality}(3) proves their equality.

For the mixed law, form all the indicated pullbacks after a map into
$X_2$. Lemma~\ref{rel:bc} identifies both routes with maps between objects
local for the pulled-back composite monomorphism. Counit compatibility
shows that their restrictions are the identity on the pulled-back input.
Faithfulness of restriction again gives equality. Induction gives the
finite-sequence assertion; the associativity just proved ensures that
the result is independent of the induction order.
\end{proof}

\begin{corollary}[Coherence with prescribed loci]\label{coh:loci}
Assume $\E$ is a topos. The exact isomorphism-locus formula is compatible with successive
extension. For the data of Theorem~\ref{coh:successive}, if
$R_0=\IsoLoc_{X_0}(e)$, then the locus after successive extension is
\[
 \forall_{k_2}\forall_{k_1}R_0
       =\forall_{k_2k_1}R_0.
\]
The canonical isomorphism on any prescribed test locus agrees for
successive and direct extension, and the agreement persists under
arbitrary base change.
\end{corollary}

\begin{proof}
The equality of subobjects follows from Theorem~\ref{rel:locus-formula}
and uniqueness of right adjoints to composite inverse-image functors.
The comparison in Theorem~\ref{coh:successive} is a map over the fixed
target $B_2$. On a locus where the extended arrow is an isomorphism,
the identification with the terminal slice object is unique. This gives
the agreement of the specified identifications. Its stability follows
from Theorem~\ref{coh:basechange} and the mixed law of
Theorem~\ref{coh:successive}.
\end{proof}

\section{Intersections, unions, and gluing}
\label{cat:lattice-section}

Locality for several subobjects is governed by their intersection, while extension from a union is obtained by gluing. These formulas follow by expressing the locality functor as exponentiation by a subterminal object.

Assume in this section that $\E$ is a topos, and fix $B\in\E$. Subobjects
of $B$ are regarded as subterminal objects of the slice $\E/B$. For
$P\hookrightarrow B$, abbreviate its locality reflector by $\Loc_P$.

\begin{lemma}[Exponential description]\label{cat:exponential}
For $F\in\E/B$ there is a natural isomorphism
\[
       \Loc_P(F)\cong F^P
\]
in $\E/B$. Under this isomorphism, the unit is the map that assigns to
an element of $F$ its constant $P$-indexed family.
\end{lemma}

\begin{proof}
For $H\in\E/B$ and $p:P\hookrightarrow B$, the adjunction yields
\[
 \Hom_B(H,\Pi_pp^*F)
 \cong\Hom_P(p^*H,p^*F)
 \cong\Hom_B(H\times_BP,F)
 \cong\Hom_B(H,F^P).
\]
The middle bijection uses the unique structure map to the subterminal
$P$. Yoneda gives the isomorphism, and the image of the identity under
these bijections identifies the units.
\end{proof}

\begin{theorem}[Normalization calculus]\label{cat:calculus}
For subobjects $P,Q\hookrightarrow B$, there are canonical natural
isomorphisms
\begin{align}
 \Loc_P\Loc_Q&\cong\Loc_{P\cap Q}
                  \cong\Loc_Q\Loc_P,\label{cat:meet}\\
 \Loc_{P\cup Q}(F)&\cong
   \Loc_P(F)\times_{\Loc_{P\cap Q}(F)}\Loc_Q(F).
                                                    \label{cat:join}
\end{align}
The maps in the pullback are restriction in the exponent, or equivalently
the maps induced by the locality units. The first isomorphisms are
compatible with permutation and parenthesization of every finite family
of subobjects. All the isomorphisms commute with arbitrary pullback of
$B$ and carry the corresponding unit maps to one another.
\end{theorem}

\begin{proof}
By Lemma~\ref{cat:exponential} and the exponential law in the slice,
\[
 \Loc_P\Loc_Q(F)\cong(F^Q)^P
       \cong F^{P\times_BQ}=F^{P\cap Q}.
\]
The symmetry and associativity of products give the two comparisons in
\eqref{cat:meet}. More explicitly, each composite represents the functor
\[
 H\longmapsto\Hom_B(H\times_BP_1\times_B\cdots\times_BP_n,F).
\]
Every comparison is induced by the canonical product comparison. Since
these product comparisons have the same projections, the permutation and
associativity coherence laws follow from their universal property. The
description of the unit in Lemma~\ref{cat:exponential} gives its
compatibility.

In a topos, the union square
\[
\begin{tikzcd}
 P\cap Q\arrow[r,hook]\arrow[d,hook]&Q\arrow[d,hook]\\
 P\arrow[r,hook]&P\cup Q
\end{tikzcd}
\]
is a pushout. Product with any $H\in\E/B$ preserves this pushout,
because the slice is cartesian closed. Applying $\Hom_B(-,F)$ gives
\begin{align*}
 \Hom_B(H,F^{P\cup Q})
 \cong{}&\Hom_B(H,F^P)\\
 &\mathbin{\times}_{\Hom_B(H,F^{P\cap Q})}\Hom_B(H,F^Q).
\end{align*}
Yoneda proves \eqref{cat:join}. Pullback preserves finite intersections
and unions of subobjects in a topos, and the base-change isomorphisms for
locality reflectors are those of Lemma~\ref{rel:bc}. Alternatively, each
displayed comparison is characterized by its projections or evaluation
map, which are preserved under pullback. This proves the final assertion.
\end{proof}

\begin{corollary}[Simultaneous locality]\label{cat:simultaneous}
An object is both $P$-local and $Q$-local if and only if it is
$(P\cap Q)$-local. If $P\subseteq Q$, every $P$-local object is
$Q$-local, and
\[
  \Loc_P\Loc_Q\cong\Loc_P\cong\Loc_Q\Loc_P.
\]
\end{corollary}

\begin{proof}
If $F$ is $P$-local and $Q$-local, the composite unit
$F\to\Loc_QF\to\Loc_P\Loc_QF$ is invertible, so
Theorem~\ref{cat:calculus} makes it $(P\cap Q)$-local. Conversely, write
$R=P\cap Q$. The normalization calculus gives
$\Loc_P\Loc_RF\cong\Loc_RF$ and
$\Loc_Q\Loc_RF\cong\Loc_RF$, compatibly with units. Hence an
$R$-local object is local for both $P$ and $Q$. The final assertion is
the case $P\cap Q=P$.
\end{proof}

There is also a version of the union formula for genuinely different
families on the two pieces. Let $p:P\hookrightarrow B$,
$q:Q\hookrightarrow B$, $r:R=P\cap Q\hookrightarrow B$, and
$v:V=P\cup Q\hookrightarrow B$. Suppose families $E_P\to P$ and
$E_Q\to Q$ are equipped with an isomorphism of their restrictions to
$R$. Denote the common restricted family by $E_R\to R$ and the glued
family by $E_V\to V$.
Explicitly, form $E_V=E_P+_{E_R}E_Q$ over $V$ using the given overlap
isomorphism. Pullback preserves this pushout. Its restriction to $P$
is $E_P+_{E_R}E_R\cong E_P$, and its restriction to $Q$ is similarly
$E_Q$. Thus the glued family and its prescribed identifications exist.

\begin{proposition}[Dependent-product gluing]\label{cat:gluing}
There is a canonical isomorphism in $\E/B$
\[
 \Pi_v(E_V)\cong
 \Pi_p(E_P)\times_{\Pi_r(E_R)}\Pi_q(E_Q).
\]
It is natural in compatible morphisms of the two families and commutes
with pullback of the entire gluing diagram.
\end{proposition}

\begin{proof}
The two maps into $\Pi_r(E_R)$ are obtained by restricting a map over
$P$ or $Q$ to $R$, followed by adjunction. A map from $H\in\E/B$ into
the displayed pullback is therefore a pair of maps
\[
 p^*H\to E_P,\qquad q^*H\to E_Q
\]
whose restrictions agree over $R$. The union pushout is stable under
pullback. Thus $v^*H$ is obtained by gluing $p^*H$ and $q^*H$ over
$r^*H$, and the pair is equivalently a map $v^*H\to E_V$. By adjunction,
this is a map $H\to\Pi_v(E_V)$. The bijection is natural in $H$, proving
the isomorphism. Its construction uses only restriction, adjunction, and
the universal property of the union pushout. These operations are
compatible with maps of the input data and with base change, proving
the remaining assertions.
\end{proof}

\begin{remark}\label{cat:gluing-scope}
The normalization and gluing results describe families in slices of a
topos. Their use for equivalence extension requires the corresponding
input families to satisfy the homotopical hypotheses of that extension
theorem. In particular, for the glued input in
Proposition~\ref{cat:gluing}, its fibration and equivalence properties
must be established in the chosen homotopical setting.
\end{remark}

\section{Equivalence extension by dependent products}\label{hom:section}

The categorical extension constructed above acquires its homotopical
properties from a mapping-path argument.  We give the argument explicitly,
including the unit comparison that proves fibrancy of its domain.  This is
the dependent-product proof of equivalence extension of
\cite[Proposition~116]{Awodey2023}; compare \cite{Sattler2017} and the
formulation by fibred Brown factorizations in
\cite[Theorem~3.3.3]{ACCRS2026}.  The coherence statements in the preceding
sections apply to this particular extension functor.

\begin{hypothesis}[Homotopical assumptions]\label{hom:context}
In addition to local cartesian closure and finite cocompleteness, assume
that $\E$ has weak factorization systems
\[
 (\Cof,\TF),\qquad (\TC,\Fib),\qquad \TC\subseteq\Cof.
\]
Put $\W=\TF\circ\TC$.  All four classes in a slice are defined by their
underlying maps.  We impose the following conditions.
\begin{enumerate}[label=\textup{(P\arabic*)},leftmargin=3em]
\item Cofibrations are monomorphisms, are stable under pullback, and are
closed under cartesian pushout-products in every slice.
\item There is an interval $I$ with endpoints $\delta_0,\delta_1:1\to I$.
For every fibration $q:B\to X$, its relative path object
\[
 P_XB=B^{X\times I}\quad\text{in }\E/X
\]
has a constant-path map $c_B:B\to P_XB$, endpoint maps
$p_0,p_1:P_XB\to B$ in $\TF$, and an endpoint-pair map
$(p_0,p_1):P_XB\to B\times_X B$ in $\Fib$.  These maps have their usual
evaluation definitions, so they are preserved by change of base up to
the canonical comparison isomorphisms.
\item For every $X$, relative $I$-homotopy on maps between fibrant objects
of $\E/X$ is an equivalence relation compatible with composition.  A map
between these objects lies in $\W$ if and only if it is invertible in
their relative homotopy category.
\end{enumerate}
\end{hypothesis}

Condition~\textup{(P3)} is a recognition statement restricted to fibrant
objects in a slice.  It does not assert the two-out-of-three property for
arbitrary maps of $\E$.  In the cartesian cubical setting it is established
before equivalence extension in
\cite[Proposition~108 and Corollary~109]{Awodey2023}. Under \textup{(P3)}, Lemma~\ref{hom:path-recognition} identifies these weak equivalences with the contractible maps defined by fibred Brown factorizations in \cite[\S3.2]{ACCRS2026}.

The weak factorization systems alone imply
\begin{equation}\label{hom:intersection}
 \TF=\Fib\cap\W.
\end{equation}
Indeed, if $f\in\Fib$ admits a factorization $f=pi$ with $i\in\TC$ and
$p\in\TF$, lifting $i$ against $f$ exhibits $f$ as a retract of $p$.
The reverse inclusion uses $\TF\subseteq\Fib$ and identity maps in $\TC$.

\begin{lemma}[Dependent products and units of trivial fibrations]
\label{hom:unit-tf}
Let $b:B'\hookrightarrow B$ be a cofibration.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=3em]
\item The functor $\Pi_b:\E/B'\to\E/B$ preserves trivial fibrations.
\item If $r:P\to B$ is a trivial fibration, then the unit
\[
 \eta_r:r\longrightarrow\Pi_b b^*r
\]
is a trivial fibration in $\E/B$, and hence on underlying objects.
\end{enumerate}
\end{lemma}

\begin{proof}
For (i), a lifting problem against $\Pi_b a$ is adjoint to a lifting
problem against $a$ with left map obtained by pulling back along $b$.
The latter is a cofibration by \textup{(P1)}.

For (ii), regard $b$ as a subterminal object $B'\hookrightarrow 1_B$ of
$\E/B$.  In that slice the object $\Pi_b b^*r$ is canonically $P^{B'}$,
and the unit is restriction $P=P^{1_B}\to P^{B'}$.  For a cofibration
$a$ of $\E/B$, the exponential--pushout-product adjunction identifies
lifting against this restriction map with lifting $a\mathbin{\square}b$
against $P\to1_B$.  The former map is a cofibration by \textup{(P1)},
and $P\to1_B$ is a trivial fibration.  This proves the assertion.
\end{proof}

We record a categorical description of the unit square used below.  It
also makes explicit which slice contains each of its four objects.

\begin{lemma}[A cartesian naturality square]\label{hom:unit-square}
Let $b:B'\hookrightarrow B$ be a monomorphism and $r:P\to B$ any map.
Write
\[
 P'=B'\times_B P,\qquad j:P'\hookrightarrow P,\qquad r':P'\to B'.
\]
Let $u:L\to P$, set $L'=j^*L$, and write $u':L'\to P'$ for its
restriction.  Put $t=ru$ and $t'=r'u'$.  Then the pullback of
\[
 \Pi_b(u'):\Pi_b(t')\longrightarrow\Pi_b(r')
\]
along $\eta_r:r\to\Pi_b(r')$ in $\E/B$, considered as an object over
$P$, is canonically $\Pi_j(u')$.  Under this identification, the map
from $u$ to that pullback is the unit $u\to\Pi_jj^*u$.
Consequently, if this unit is invertible, the square
\begin{equation}\label{hom:unit-square-display}
\begin{tikzcd}[column sep=large,row sep=large]
 L \arrow[r,"\eta_t"] \arrow[d,"u"'] &
 \operatorname{dom}(\Pi_b t') \arrow[d,"\operatorname{dom}(\Pi_bu')"]\\
 P \arrow[r,"\eta_r"'] & \operatorname{dom}(\Pi_b r')
\end{tikzcd}
\end{equation}
is a pullback.  In particular this holds if $u$ belongs to the essential
image of $\Pi_j$.
\end{lemma}

\begin{proof}
Test the stated pullback against an arbitrary object $a:T\to P$.
A map from $T$ into it over $P$ is a map
$T\to\operatorname{dom}(\Pi_b t')$ over $B$ whose composite with
$\Pi_b(u')$ is $\eta_r a$.  By the adjunction $b^*\dashv\Pi_b$, this
is exactly a map $b^*T\to L'$ over $B'$ whose composite with $u'$ is
the canonical map $b^*T\to P'$.  Thus it is a map $j^*T\to u'$ in
$\E/P'$.  A second adjunction identifies these maps with maps
$T\to\Pi_j u'$ in $\E/P$.  Yoneda proves the first assertion.  The
induced map from $u$ corresponds under these adjunctions to the identity
on $u'$, which characterizes the unit for $j^*\dashv\Pi_j$.
Finally, $j$ is monic, so its counit $j^*\Pi_j\to\id$ is invertible;
the unit is therefore invertible on the essential image of $\Pi_j$.
\end{proof}

\begin{construction}[Relative mapping paths]\label{hom:mapping-path}
For a map $a:A\to B$ over $X$ with $B\to X$ a fibration, define
\[
 M_X(a)=A\times_{B,p_0}P_XB.
\]
Write $r_a:M_X(a)\to A$ and $u_a:M_X(a)\to P_XB$ for the
projections, set $t_a=p_1u_a$, and define
$s_a:A\to M_X(a)$ using the constant path at $a$.
Then
\begin{equation}\label{hom:mapping-path-identities}
 r_as_a=\id_A,\qquad t_as_a=a,
 \qquad r_a\in\TF.
\end{equation}
If $A\to X$ is also a fibration, then $t_a$ is a fibration: its map to
$A\times_X B$ is the pullback of $(p_0,p_1)$, and the projection
$A\times_X B\to B$ is a pullback of $A\to X$.
All these constructions commute with change of $X$ by the canonical
base-change isomorphisms for relative exponentials and pullbacks.
\end{construction}

\begin{lemma}[Mapping-path recognition]\label{hom:path-recognition}
For a map $a:A\to B$ between fibrant objects of $\E/X$,
\[
 a\in\W\quad\Longleftrightarrow\quad t_a\in\TF.
\]
\end{lemma}

\begin{proof}
The three objects $A,B,M_X(a)$ are fibrant over $X$.  The map $r_a$ is
a trivial fibration, hence is invertible in the relative homotopy
category by \textup{(P3)}.  Its section $s_a$ is its inverse in that
category.  The identity $a=t_as_a$ therefore shows that $a$ is invertible
there if and only if $t_a$ is.  Apply \textup{(P3)}, the fibrancy of
$t_a$, and \eqref{hom:intersection}.
\end{proof}

\begin{theorem}[Dependent-product equivalence extension]
\label{hom:eep}
Assume Hypothesis~\ref{hom:context}.  Let $k:X'\hookrightarrow X$ be
a cofibration, let $q:B\to X$ and $p':A'\to X'$ be fibrations, and
write $B'=k^*B$, $q':B'\to X'$, and $b:B'\hookrightarrow B$.
For a weak equivalence $e:A'\to B'$ over $X'$, define
\begin{equation}\label{hom:eep-formula}
 w:\ A\longrightarrow B\ :=\Pi_b(e),\qquad p=qw.
\end{equation}
Then $p$ is a fibration, $w$ is a weak equivalence over $X$, and the
counit identifies its restriction along $b$ with $e$.  Equivalently,
the restriction of $p$ along $k$ is $p'$ with its given comparison to
$q'$.
\end{theorem}

\begin{proof}
Since $b$ is monic, the counit $b^*\Pi_b(e)\cong e$ gives the restriction assertion. To prove fibrancy and weak equivalence, we first show that the mapping-path projection $t$ of $w$ is a trivial fibration. The family $p$ is then a retract of a fibration, so mapping-path recognition applies to $w$.

Let $P=P_XB$ with endpoints $p_0,p_1:P\to B$.  Let
$P'=P_{X'}B'\cong X'\times_XP$, and let $j:P'\hookrightarrow P$.
For both $\epsilon=0,1$ the square
\begin{equation}\label{hom:two-endpoint-squares}
\begin{tikzcd}[column sep=large,row sep=large]
 P' \arrow[r,hook,"j"] \arrow[d,"p'_\epsilon"'] &
 P \arrow[d,"p_\epsilon"]\\
 B' \arrow[r,hook,"b"'] & B
\end{tikzcd}
\end{equation}
is a pullback.  Both endpoints have the same image in $X$, which is
essential to using the same $j$ in these two squares.

Form $M=M_X(w)$ with maps $r:M\to A$, $u:M\to P$, $s:A\to M$, and
$t=p_1u:M\to B$.  Restriction gives the corresponding construction
$M'=M_{X'}(e)$ and maps $r',u',s',t'$.  Since $e$ is a weak equivalence
between fibrant objects over $X'$, Lemma~\ref{hom:path-recognition}
gives
\[
 t':M'\longrightarrow B'\quad\text{in }\TF.
\]
Beck--Chevalley for \eqref{hom:two-endpoint-squares} with $\epsilon=0$
gives, as objects of $\E/P$,
\begin{equation}\label{hom:local-mapping-path}
 u=p_0^*w=p_0^*\Pi_b(e)
   \cong\Pi_j\bigl((p'_0)^*e\bigr)=\Pi_j(u').
\end{equation}
Now use Lemma~\ref{hom:unit-square} with $r$ in that lemma equal to
$p_1:P\to B$.  Equation~\eqref{hom:local-mapping-path} shows that
its locality hypothesis holds, so
\begin{equation}\label{hom:mapping-path-unit}
\begin{tikzcd}[column sep=large,row sep=large]
 M \arrow[r,"\eta_t"] \arrow[d,"u"'] &
 \operatorname{dom}(\Pi_b t') \arrow[d,"\operatorname{dom}(\Pi_bu')"]\\
 P \arrow[r,"\eta_{p_1}"'] &
 \operatorname{dom}(\Pi_b p'_1)
\end{tikzcd}
\end{equation}
is a pullback.  The bottom map is a trivial fibration by
Lemma~\ref{hom:unit-tf}, since $p_1$ is a trivial fibration and $b$ is a
cofibration.  Thus $\eta_t$ is a trivial fibration.  The object
$\Pi_b t'$ is itself a trivial fibration by the same lemma, and the
factorization
\[
 t=(\Pi_b t')\eta_t
\]
proves $t\in\TF$.

Consequently $qt:M\to X$ is a fibration.  The identities
$rs=\id_A$, $qt=pr$, and $qts=p$ exhibit $p:A\to X$ as its retract
in $\E/X$.  Hence $p\in\Fib$.  We may now apply
Lemma~\ref{hom:path-recognition} to $w$, obtaining $w\in\W$ from
$t\in\TF$.
\end{proof}

The restriction, normalization, base-change, and composition isomorphisms of Theorem~\ref{hom:eep} are those of the dependent-product functor established in Sections~\ref{cat:section}--\ref{cat:lattice-section}.

\section{Comparison maps and their parameters}
\label{cmp:section}

The universe construction starts with a comparison map obtained by lifting. The comparison lemma identifies every such lift as a relative homotopy equivalence; an exponential pullback then represents all the choices in one object.

\begin{lemma}[Relative comparison]\label{cmp:comparison}
Assume Hypothesis~\ref{hom:context}.  In a commutative square
\begin{equation}\label{cmp:square}
\begin{tikzcd}[column sep=large,row sep=large]
 A\arrow[r,"u"]\arrow[d,"v"']&C\arrow[d,"g"]\\
 B\arrow[r,"f"']&D
\end{tikzcd}
\end{equation}
suppose $u,v\in\TC$ and $f,g\in\Fib$.  There is a diagonal
$e:B\to C$ with $ev=u$ and $ge=f$.  Every such diagonal is a weak
equivalence over $D$.  More precisely, it admits a homotopy inverse
over $D$, and the two inverse homotopies can be chosen constant on $A$.
\end{lemma}

\begin{proof}
The lifting property of $g$ against $v$ gives $e$.  Independently, lift
$u$ against $f$ to obtain $r:C\to B$ satisfying $ru=v$ and $fr=g$.
For any chosen diagonal $e$, the maps $re,\id_B:B\to B$ lie over $D$
and agree after composition with $v$.  The square
\[
\begin{tikzcd}[column sep=large,row sep=large]
 A\arrow[r,"c_Bv"]\arrow[d,"v"']&
 P_DB\arrow[d,"{(p_0,p_1)}"]\\
 B\arrow[r,"{(re,\id_B)}"']&B\times_D B
\end{tikzcd}
\]
therefore commutes.  Its right map is a fibration, so it has a diagonal
$H_B:B\to P_DB$.  This is a homotopy from $re$ to $\id_B$ over $D$
whose restriction to $A$ is the constant homotopy at $v$.
Lifting $u$ against the endpoint-pair fibration for $P_DC$ similarly
gives a homotopy from $er$ to $\id_C$, constant at $u$ on $A$.
Thus $e$ is invertible in the relative homotopy category.  Condition
\textup{(P3)} implies that $e$ is a weak equivalence.  No cancellation
argument involving arbitrary weak equivalences is used.
\end{proof}

\begin{remark}\label{cmp:necessity}
The hypotheses on $f$ and $g$ in Lemma~\ref{cmp:comparison} are
essential.  If its conclusion were imposed on arbitrary $f,g$, take
$u=\id_A$, $v=g=t:A\to B$ and $f=\id_B$ for any $t\in\TC$.
The claimed diagonal would be a two-sided inverse to $t$.
Thus that stronger assertion would force every trivial cofibration to
be invertible.  The fibration hypotheses are present in the diagram
of \cite[Lemma~121]{Awodey2023}.
\end{remark}

\begin{hypothesis}[Cartesian parameters]\label{cmp:cartesian}
For the remainder of this section assume in addition that every object
is cofibrant and that
\[
 a\mathbin{\square}v\in\TC
 \quad\text{whenever }a\in\Cof\text{ and }v\in\TC.
\]
For the assertions concerning cubes, also assume
$\partial I=(\delta_0,\delta_1):1+1\to I$ is a cofibration.
\end{hypothesis}

These assumptions make the construction uniform in arbitrary parameter
objects.  In particular, $T\times v$ is a trivial cofibration for every
$T$, by applying the mixed pushout-product condition to
$\varnothing\to T$ and $v$.

\begin{definition}[Object of comparison diagonals]\label{cmp:object}
For the square \eqref{cmp:square}, form
\[
 L=C^A\times_{D^A}D^B,
 \qquad
 \lambda:C^B\longrightarrow L,
 \quad\lambda(e)=(ev,ge).
\]
The pair $(u,f)$ determines a map $\ell:1\to L$.  Define
\begin{equation}\label{cmp:parameter-pullback}
 Q=\Comp(u,v;f,g)=1\times_L C^B.
\end{equation}
Its representing property identifies maps $T\to Q$ with maps
$e_T:B\times T\to C$ satisfying
\[
 e_T(v\times\id_T)=u\operatorname{pr}_A,
 \qquad ge_T=f\operatorname{pr}_B.
\]
\end{definition}

\begin{theorem}[Universal comparisons and coherent parameters]
\label{cmp:space}
Under Hypotheses~\ref{hom:context} and \ref{cmp:cartesian}, let
\eqref{cmp:square} satisfy the assumptions of
Lemma~\ref{cmp:comparison}.  Then:
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=3em]
\item $Q\to1$ is a trivial fibration.  In particular $Q$ has a global
point, is fibrant, and all of its global points represent diagonals.
\item Evaluation gives a universal comparison
\[
 \widehat e_Q:B\times Q\longrightarrow C\times Q
\]
over $D\times Q$ and under $A\times Q$.  It is a weak equivalence.
\item For every map $t:T\to Q$, its specialization
$\widehat e_t:B\times T\to C\times T$ is a weak equivalence over
$D\times T$.  Specialization is compatible with identity maps and
composition of parameter maps.
\item For each $n\geq0$, every map $\partial I^n\to Q$ extends to
$I^n\to Q$.  More generally, for every $T$, every map
$T\times\partial I^n\to Q$ extends to $T\times I^n\to Q$.
\end{enumerate}
\end{theorem}

\begin{proof}
For a cofibration $a$, the exponential--pushout-product adjunction gives
\[
 a\mathrel{\perp}\lambda
 \quad\Longleftrightarrow\quad
 a\mathbin{\square}v\mathrel{\perp}g.
\]
The right-hand lifting property holds because
$a\mathbin{\square}v\in\TC$ and $g\in\Fib$.
Consequently $\lambda\in\TF$, and its pullback $Q\to1$ lies in
$\TF$.  The cofibrancy of $1$ supplies a global point.

The defining map $Q\to C^B$ transposes to
$e_Q:B\times Q\to C$.  Put
$\widehat e_Q=(e_Q,\operatorname{pr}_Q)$.
It is a diagonal of the product of \eqref{cmp:square} with $Q$.
The two maps from $A\times Q$ are trivial cofibrations and the two maps
to $D\times Q$ are fibrations.  Lemma~\ref{cmp:comparison} shows that
$\widehat e_Q$ is a weak equivalence.  The same argument with any $T$
proves (iii); it does not require arbitrary pullbacks to preserve weak
equivalences.  Compatibility with parameter composition follows from
the representing property of $Q$ and evaluation.

Define $\partial I^0\to I^0$ to be $\varnothing\to1$, and for
$n\geq1$ define the boundary inclusion by the $n$-fold pushout-product
of $\partial I\to I$.  These maps are cofibrations by the hypotheses.
Their products with $T$ are also cofibrations, since every object is
cofibrant and cofibrations are closed under pushout-products.
Lifting these maps against $Q\to1$ proves (iv).
\end{proof}

Thus comparison diagonals form a trivially fibrant parameter object. Theorem~\ref{cmp:space} extends specified cubical boundaries of choices; selecting a point naturally in the original square is a separate requirement, addressed in Proposition~\ref{ex:graph-choice}.

\section{Relative universe fillers}\label{uni:section}

To fill a universe boundary, the extended family must recover the given families on both the boundary cylinder and the graph. The exact restriction theorem supplies the graph isomorphism, and cartesian realignment turns these compatible identifications into a strict boundary equality for the classifier.

\begin{hypothesis}[Universes and graph boundaries]\label{uni:context}
Assume Hypothesis~\ref{hom:context} and the following additional conditions.
\begin{enumerate}[label=\textup{(U\arabic*)},leftmargin=3em]
\item The pair $(\TC,\Fib)$ satisfies Frobenius: pulling back a trivial
cofibration along a fibration gives a trivial cofibration.
Every graph $\langle1_Y,j\rangle:Y\to Y\times I$, for $j:Y\to I$,
belongs to $\TC$.
\item For a cofibration $c:C\hookrightarrow Z$ and $i:Z\to I$, set
\[
 M=Z+_C(C\times I),\qquad
 m=c\otimes_i\delta:M\longrightarrow Z\times I,
\]
where the maps from $C$ are $c$ and $\langle1_C,ic\rangle$.
The map $m$ is a trivial cofibration. These maps detect fibrancy:
an object having the right lifting property against all such $m$ is fibrant.
\item A pullback-stable class $\mathscr S$ of small fibrations is classified
by a fibration $\pi:\widetilde U\to U$ in $\mathscr S$.
If both input fibrations of Theorem~\ref{hom:eep} belong to $\mathscr S$,
the extended fibration belongs to $\mathscr S$.
\item The universe has cartesian realignment. Explicitly, for
$F\to X$ in $\mathscr S$, a cofibration $j:N\hookrightarrow X$, a map
$a:N\to U$, and a specified isomorphism
\[
 \theta_N:j^*F\xrightarrow{\cong}a^*\widetilde U,
\]
there are $d:X\to U$ and an isomorphism
$\theta:F\xrightarrow{\cong}d^*\widetilde U$ with
$dj=a$ and $j^*\theta=\theta_N$, using the prescribed pullback comparisons.
\end{enumerate}
\end{hypothesis}

The last condition specifies both maps in a classifying square.
It is the relative classification property in \cite[condition~$(2')$]{Shulman2015}; see also \cite[Definition~1.1.4, axiom~(U8)]{GSS2026}. Its formulation for underlying families permits
the choice of a fibration structure to change during realignment.
If structures are part of the objects being classified, the condition is
instead imposed in that category of structured families.
The Frobenius condition is studied in \cite{GambinoSattler2017}.
In cartesian cubical sets, the graph and universe ingredients are
established in \cite[\S\S3,5--8]{Awodey2023}.

The descent needed here follows from the ambient categorical assumptions.

\begin{lemma}[Gluing prescribed identifications]\label{uni:descent}
In a finitely cocomplete locally cartesian closed category every existing
pushout is stable under pullback. Let $M=X_1+_{X_0}X_2$ be such a
pushout and let $F,G\in\E/M$. Isomorphisms between their restrictions
to $X_1$ and $X_2$ that agree on $X_0$ glue to a unique isomorphism
$F\cong G$ over $M$.
\end{lemma}

\begin{proof}
For every $h:Y\to M$, the functor $h^*$ has the right adjoint $\Pi_h$,
so $h^*$ preserves the pushout, computed in the corresponding slices.
In particular, pullback along $F\to M$ writes the total object $F$ as
the pushout of its restrictions to $X_1$ and $X_2$.
The two given maps to $G$ therefore glue uniquely to a map over $M$.
Applying the same argument to their inverses gives a map $G\to F$.
Each composite is the identity on the two pieces, and hence globally,
by the pushout property. This proves the assertion.
\end{proof}

Fix $c:C\hookrightarrow Z$ and $i:Z\to I$. A classified boundary
consists of small fibrations
\[
 p_A:A\to C\times I,\qquad p_B:B\to Z,
\]
an isomorphism $\alpha:A_c\xrightarrow{\cong}c^*B$, where
$A_c=\langle ic\rangle^*A$, and classifying squares with bottom maps
$a:C\times I\to U$ and $b_0:Z\to U$ satisfying
\[
 a\langle ic\rangle=b_0c.
\]
The chosen classifying squares are required to induce $\alpha$.
Equivalently these data come from a map $\chi:M\to U$ and its
classifying family, with specified pullback representatives on the two
pieces. Write $p_c:A_c\to C$.

\begin{theorem}[Relative fibrancy construction]\label{uni:fibrancy}
Assume Hypothesis~\ref{uni:context}. For every classified boundary there
are a small fibration $p_D:D\to Z\times I$, a weak equivalence
$f:D\to B\times I$ over $Z\times I$, and isomorphisms
\[
 \beta:(c\times I)^*D\xrightarrow{\cong}A,
 \qquad
 \gamma:\langle i\rangle^*D\xrightarrow{\cong}B
\]
whose comparison over $C$ is exactly $\alpha$.
There is a classifying square for $D$ whose bottom map
$d:Z\times I\to U$ satisfies
\[
 dm=\chi.
\]
Consequently $U$ is fibrant.
\end{theorem}

\begin{proof}
Consider the square
\begin{equation}\label{uni:comparison-square}
\begin{tikzcd}[column sep=large,row sep=large]
 A_c\arrow[r,"{\langle1_{A_c},icp_c\rangle}"]
 \arrow[d,"\sigma"']&A_c\times I\arrow[d,"p_c\times I"]\\
 A\arrow[r,"p_A"']&C\times I.
\end{tikzcd}
\end{equation}
Its top map is a graph and hence a trivial cofibration.
The map $\sigma$ is the pullback of the graph
$\langle ic\rangle:C\to C\times I$ along $p_A$; Frobenius makes it
a trivial cofibration. Both maps into $C\times I$ are fibrations:
the right map is a pullback of $p_c$. Lemma~\ref{cmp:comparison} gives
a weak equivalence $e_A:A\to A_c\times I$ over $C\times I$ and under
$A_c$. Consequently
\[
 e=(\alpha\times I)e_A:A\longrightarrow(c^*B)\times I
\]
is a weak equivalence whose graph restriction is the specified
isomorphism $\alpha$. Composition with an isomorphism preserves
$\W=\TF\circ\TC$, independently of two-out-of-three.

Let $B'=c^*B$ and let $b:B'\hookrightarrow B$ be the pullback of $c$.
Apply Theorem~\ref{hom:eep} with base inclusion $c\times I$ and put
\begin{equation}\label{uni:dependent-product}
 f=\Pi_{b\times I}(e):D\longrightarrow B\times I,
 \qquad p_D=(p_B\times I)f.
\end{equation}
The theorem gives the fibration and weak-equivalence assertions, and
\textup{(U3)} gives smallness. The counit supplies $\beta$.

Apply Theorem~\ref{rel:exact} to the test map
$\langle i\rangle:Z\to Z\times I$.
The input restriction is $\alpha$, so the graph restriction of $f$ is an
isomorphism. Identifying the graph restriction of $B\times I$ with
$B$, use this actual restricted map as $\gamma$.
Counit compatibility gives the identity
\begin{equation}\label{uni:boundary-identity}
 c^*\gamma=\alpha\,\langle ic\rangle^*\beta
\end{equation}
after the canonical interchange of pullbacks.
In total-space terms the same conclusion is the calculation
\[
 \langle1_B,ip_B\rangle^*f\cong\Pi_b(\alpha),
\]
whose right side is terminal in $\E/B$.

The specified classifying squares for $A$ and $B$, together with
$\beta,\gamma$ and \eqref{uni:boundary-identity}, give compatible
isomorphisms between $m^*D$ and $\chi^*\widetilde U$ on the two pieces
of $M$. Lemma~\ref{uni:descent} gives a specified global isomorphism
\[
 \theta_M:m^*D\xrightarrow{\cong}\chi^*\widetilde U.
\]
Apply cartesian realignment to $(D,m,\chi,\theta_M)$.
It produces the asserted classifying square and the strict equality
$dm=\chi$. Finally every lifting problem against a map $m$ determines
just such a classified boundary by pulling back $\pi$.
Condition~\textup{(U2)} therefore proves fibrancy of $U$.
\end{proof}

For a chosen comparison $e_A$, every categorical comparison in this
proof is the one established in Sections~\ref{rel:section} and
\ref{coh:section}. The first choice can also be retained as a parameter.

\begin{theorem}[A family of universe fillers]\label{uni:parameter}
Assume Hypotheses~\ref{uni:context} and \ref{cmp:cartesian}.
For a fixed classified boundary $\xi$, let $Q_\xi$ be the comparison
object for \eqref{uni:comparison-square}. Then $Q_\xi\to1$ is a
trivial fibration, and there exist a small fibration
\[
 D_\xi\longrightarrow Z\times I\times Q_\xi
\]
and a classifying map
\[
 d_\xi:Z\times I\times Q_\xi\longrightarrow U
\]
with the following properties.
\begin{enumerate}
\item Its restrictions to $(C\times I)\times Q_\xi$ and to
$Z\times Q_\xi$ along the graph of $i$ have specified canonical
identifications with the constant parameter families
$A\times Q_\xi$ and $B\times Q_\xi$, with identification
$\alpha\times\id_{Q_\xi}$.
\item The boundary equality is strict:
\[
 d_\xi(m\times\id_{Q_\xi})=\chi\operatorname{pr}_M.
\]
\item For every $t:T\to Q_\xi$, the pulled-back family is canonically
the dependent-product extension of the comparison represented by $t$.
These identifications respect all composites of parameter maps.
The corresponding classifying map is
$d_\xi(\id_{Z\times I}\times t)$.
\item Every map $h:T\times\partial I^n\to Q_\xi$ extends to
$\bar h:T\times I^n\to Q_\xi$. Composing $\bar h$ with $d_\xi$
gives a compatible extension of the resulting family of universe
fillers, relative to the fixed boundary classifier $\chi$.
\end{enumerate}
\end{theorem}

\begin{proof}
Theorem~\ref{cmp:space} gives $Q_\xi$ and the universal weak
equivalence
\[
 e_{A,Q}:A\times Q_\xi\longrightarrow A_c\times I\times Q_\xi
\]
over $C\times I\times Q_\xi$, under $A_c\times Q_\xi$.
Compose it with $\alpha\times\id_{I\times Q_\xi}$ and apply
Theorem~\ref{hom:eep} along
$(c\times I)\times\id_{Q_\xi}$.
The resulting arrow is the dependent product along
$(b\times I)\times\id_{Q_\xi}$. Its domain family is small by
\textup{(U3)}. Theorem~\ref{rel:exact} gives the graph isomorphism,
including the specified comparison $\alpha\times\id_{Q_\xi}$.

Product with $Q_\xi$ preserves the boundary pushout, and
$m\times\id_{Q_\xi}$ is a cofibration. Repeat the descent and
cartesian realignment step of Theorem~\ref{uni:fibrancy} once over
this product boundary. This gives $d_\xi$ with the strict equality
in (ii).

For $t:T\to Q_\xi$, Theorem~\ref{coh:basechange} identifies the
specialization with dependent-product extension of the specialized
comparison. Theorem~\ref{cmp:space} verifies that this comparison is
a weak equivalence, without invoking pullback stability for arbitrary
weak equivalences. The coherence laws in Theorem~\ref{coh:basechange}
give the compatibility of these identifications; compatibility of the
displayed classifying maps follows by composition of actual maps.
Finally, lift $T\times\partial I^n\to Q_\xi$ against the trivial
fibration $Q_\xi\to1$. Composing with $d_\xi$ proves (iv), and
(ii) makes this construction relative to $\chi$.
\end{proof}

The parameter theorem gives one family after a realignment has been
chosen for the fixed boundary $\xi$. It retains all comparison choices
inside that family. Its cubical extension statement is about
comparison-parameterized families of fillers. A natural point of
$Q_\xi$, or a natural choice of realignment as $\xi$ varies, is an
additional structure. The finite-groupoid example below distinguishes
these requirements.

\begin{theorem}[The space of strict universe fillers]\label{uni:all-fillers}
Assume Hypotheses~\ref{uni:context} and \ref{cmp:cartesian}. Fix a
classified boundary $\xi$ with classifier $\chi:M\to U$, and put
$X=Z\times I$, so that $m:M\to X$ is its boundary inclusion.
Let $\ulcorner\chi\urcorner:1\to U^M$ be the transpose of $\chi$, and
define $H_\chi$ by the pullback square
\begin{equation}\label{uni:all-fillers-pullback}
\begin{tikzcd}[column sep=large,row sep=large]
 H_\chi\arrow[r]\arrow[d]&U^X\arrow[d,"U^m"]\\
 1\arrow[r,"\ulcorner\chi\urcorner"']&U^M.
\end{tikzcd}
\end{equation}
Then the following assertions hold.
\begin{enumerate}
\item Maps $T\to H_\chi$ correspond naturally to maps
      $d:X\times T\to U$ satisfying
      \[
       d(m\times\id_T)=\chi\operatorname{pr}_M.
      \]
      Thus $H_\chi$ represents all strict fillers of the fixed boundary.
\item The map $H_\chi\to1$ is a trivial fibration. For every object
      $T$ and every $n\geq0$, a family of strict fillers parameterized by
      $T\times\partial I^n$ extends to one parameterized by
      $T\times I^n$, preserving the boundary equality.
\item The classifying map $d_\xi$ of Theorem~\ref{uni:parameter}
      induces a map
      \[
        \Phi_\xi:Q_\xi\longrightarrow H_\chi.
      \]
      Every such map arising from a choice of the realignment in that
      theorem is a weak equivalence.
\end{enumerate}
\end{theorem}

\begin{proof}
The exponential adjunction and the defining pullback give (i), including
its naturality in $T$. By Theorem~\ref{uni:fibrancy}, $U\to1$ is a
fibration. For any cofibration $a$, the exponential--pushout-product
adjunction identifies lifting $a$ against $U^m$ with lifting
$a\mathbin{\square}m$ against $U\to1$. The map $m$ is a trivial
cofibration, so the mixed pushout-product hypothesis makes
$a\mathbin{\square}m$ a trivial cofibration. Therefore
$U^m\in\TF$. Its pullback $H_\chi\to1$ also belongs to $\TF$.

The maps $\partial I^n\to I^n$ are cofibrations, including
$\partial I^0\to I^0=\varnothing\to1$. Their products with $T$ are
cofibrations as well. A lifting problem against $H_\chi\to1$ extends
any map $T\times\partial I^n\to H_\chi$ to $T\times I^n\to H_\chi$.
The representing property in (i) translates this extension into the
asserted family of strict fillers.

The strict boundary equality for $d_\xi$ makes its transpose factor
through the pullback \eqref{uni:all-fillers-pullback}, giving
$\Phi_\xi$. Both $Q_\xi\to1$ and $H_\chi\to1$ are trivial
fibrations, and hence their domains are fibrant. In the relative
homotopy category over $1$, their classes are invertible by
\textup{(P3)}. The identity
\[
  (H_\chi\to1)\,\Phi_\xi=(Q_\xi\to1)
\]
therefore makes $[\Phi_\xi]$ invertible. Applying \textup{(P3)} again
shows that $\Phi_\xi\in\W$. This argument uses the homotopy category
of fibrant objects and applies to every permitted choice of $d_\xi$.
\end{proof}

\begin{remark}\label{uni:all-fillers-scope}
Theorem~\ref{uni:all-fillers} includes strict classifiers obtained from
different choices of comparison and realignment for the fixed boundary.
For example, any two such classifiers are joined by an $I$-parameter
family through strict fillers, and every specified cubical boundary of
these families extends. These statements concern the maps into $U$ with
their fixed boundary value. Additional prescribed identifications of
their total families would be additional data, and the theorem does not
choose a point of $H_\chi$ naturally as the boundary $\chi$ varies.
\end{remark}

\section{Smallness and model recognition}\label{size:section}

We make the size condition in \textup{(U3)} explicit in a presheaf topos.
Let $\E=\Set^{\mathcal A^{\mathrm{op}}}$, where $\mathcal A$ is small.
A map $p:F\to X$ is \emph{$\kappa$-small} if each set-theoretic fibre
of $p_a:F(a)\to X(a)$ has cardinality less than $\kappa$.

\begin{proposition}[Smallness of dependent-product extension]
\label{size:bound}
Let $\kappa$ be strongly inaccessible and larger than the cardinality
of the set of arrows of $\mathcal A$. Let $k:X'\hookrightarrow X$ be
a monomorphism and set $b:X'\times_XB\hookrightarrow B$.
If $q:B\to X$ and
$p':A'\to X'$ are $\kappa$-small and
$e:A'\to X'\times_XB$ lies over $X'$, then the family
\[
 p=q\Pi_b(e):A\longrightarrow X
\]
is $\kappa$-small. This statement is independent of fibrancy and weak
equivalence.
\end{proposition}

\begin{proof}
Fix $a\in\mathcal A$ and $x\in X(a)$. A point of the fibre of
$A(a)\to X(a)$ first chooses $y\in B(a)_x$. The fibre of
$\Pi_b(e)$ over $y$ is the set of sections of the restricted family
over the pullback of $B'\hookrightarrow B$ along
$y:\mathcal A(-,a)\to B$. Such a section is a compatible collection indexed
by arrows $\alpha:d\to a$ for which $B(\alpha)y$ belongs to $B'(d)$.
There are fewer than $\kappa$ such arrows. For each index, the available
values belong to
\[
 e_d^{-1}(B(\alpha)y),
\]
a subset of a fibre of $p'_d$, of cardinality less than $\kappa$.
The compatibility equations cut out a subset of their product.
Strong inaccessibility bounds that product by a cardinal less than
$\kappa$, including the empty product. There are fewer than $\kappa$
possible $y$, and regularity bounds their disjoint union by a cardinal
less than $\kappa$. This proves the claim for every $a,x$.
\end{proof}

\begin{corollary}[Size-indexed fibrant universes]\label{size:universes}
Suppose the homotopical and graph assumptions above hold in the
presheaf topos, and for each $\kappa$ in a collection $\mathcal K$ of
cardinals as in Proposition~\ref{size:bound} there is a universe
$\pi_\kappa:\widetilde U_\kappa\to U_\kappa$ for the
$\kappa$-small fibrations with cartesian realignment.
Then every $U_\kappa$ is fibrant, and every $\kappa$-small fibration
extends, still $\kappa$-small, along every trivial cofibration.
If every fibration is $\kappa$-small for some $\kappa\in\mathcal K$,
all fibrations have the extension property.
\end{corollary}

\begin{proof}
Proposition~\ref{size:bound} verifies the extension-smallness clause of
\textup{(U3)}. Theorem~\ref{uni:fibrancy} proves fibrancy of each
$U_\kappa$. For a classified fibration $F\to Y$ and a trivial
cofibration $j:Y\to Z$, extend its classifier $Y\to U_\kappa$
across $j$ by fibrancy. Pulling back $\pi_\kappa$ gives the required
extension, with the chosen comparison on $Y$.
For the last assertion choose an admissible $\kappa$ separately for
each fibration. No single universe for families of unbounded size
is required.
\end{proof}

\begin{proposition}[Verification of the model recognition conditions]
\label{size:recognition}
Hypothesis~\ref{hom:context} implies the following statements.
\begin{enumerate}
\item In a commuting triangle $A\to Y\to X$ with $A\to Y$ and
$A\to X$ in $\TC$ and $f:Y\to X$ in $\Fib$, the map $f$
belongs to $\TF$.
\item Within the subcategory of fibrations, trivial fibrations satisfy
two-out-of-three.
\item Trivial fibrations extend along every cofibration.
\end{enumerate}
\end{proposition}

\begin{proof}
For (i), apply Lemma~\ref{cmp:comparison} to the square with top
$A\to X$, left side $A\to Y$, bottom $f:Y\to X$, and right side
$\id_X$. Its diagonal is necessarily $f$. Hence $f\in\W$, and
\eqref{hom:intersection} gives $f\in\TF$.
For (ii), a composable pair of fibrations $A\to B\to C$ gives three
fibrant objects of $\E/C$. By \textup{(P3)}, the weak equivalences
between them are exactly the isomorphisms in their relative homotopy
category, which satisfy two-out-of-three. All three maps are fibrations,
so \eqref{hom:intersection} gives the assertion for trivial fibrations.
For (iii), let $j:Y\hookrightarrow Z$ be a cofibration and $p:F\to Y$
a trivial fibration. By Lemma~\ref{hom:unit-tf}(i), the object
$\Pi_j(p)$ is a trivial fibration over $Z$. Since $j$ is monic, its
counit identifies the restriction with $p$.
\end{proof}

\begin{corollary}[Model structure from cofinal universes]
\label{size:model}
Under the hypotheses of Corollary~\ref{size:universes}, suppose every
fibration is classified at some level in $\mathcal K$.
Then $\W=\TF\circ\TC$ satisfies two-out-of-three, and
$(\Cof,\W,\Fib)$ is a right proper model structure.
\end{corollary}

\begin{proof}
Corollary~\ref{size:universes} gives extension of all fibrations along
trivial cofibrations. Proposition~\ref{size:recognition} verifies the
span property, the relative two-out-of-three condition for trivial
fibrations, and extension of trivial fibrations. Frobenius is part of
\textup{(U1)}. These are precisely the hypotheses of
\cite[Theorem~2.8]{Sattler2017}, which gives the asserted model structure
and right properness. The ambient presheaf topos has all small limits
and colimits.
\end{proof}

\section{Examples and the limits of natural choice}\label{sec:examples}

The coherence of dependent-product extension concerns an operation on a
specified arrow.  The comparison arrow used to produce the input to that
operation may involve a choice of lift.  The following example distinguishes
these two statements within the usual Kan--Quillen model category.

\begin{proposition}[An obstruction to natural graph comparison]\label{ex:graph-choice}
There is no choice of graph-comparison maps that is natural under all
isomorphisms of the underlying graph data, even for diagrams consisting of
nerves of finite groupoids in simplicial sets.
\end{proposition}

\begin{proof}
For a nonempty finite set $S$, let $\mathbb J(S)$ be the groupoid with object
set $S$ and exactly one morphism between every ordered pair of objects.
Its nerve $N\mathbb J(S)$ is a contractible Kan complex.  Set
\[
 I=N\mathbb J(\{0,1\}),\qquad
 A=N\mathbb J(\{a,b,c\}),
\]
and let $p:A\to I$ be induced by $p(a)=p(b)=0$ and $p(c)=1$.
The underlying functor is an isofibration: an isomorphism with source $p(x)$
can be lifted to the unique isomorphism from $x$ to any object over its target.
Consequently $p$ is a Kan fibration.  Its fibre at $0$ is
\[
 A_0=N\mathbb J(\{a,b\}).
\]
Both $A_0\hookrightarrow A$ and $A_0\times\{0\}\hookrightarrow A_0\times I$
are monomorphisms and weak equivalences. Thus Lemma~\ref{cmp:comparison}
applies, and there exist maps
\[
 e:A\longrightarrow A_0\times I
 \quad\text{over }I,\qquad
 e|_{A_0}=\langle\id_{A_0},0\rangle.
\]
For example, the functor that sends $c$ to $(a,1)$ and sends $a,b$ to
$(a,0),(b,0)$ respectively induces such a map.  Every such map is a weak
equivalence, since its source and target are nonempty contractible Kan
complexes.

Let $\sigma:A\to A$ interchange $a,b$ and fix $c$.  This is an automorphism
over $I$, and it induces the transposition $\sigma_0:A_0\to A_0$ on the fibre.
Naturality under this automorphism would require
\begin{equation}\label{eq:graph-equivariance-obstruction}
 e\sigma=(\sigma_0\times\id_I)e.
\end{equation}
At the vertex $c$, the left-hand side is $e(c)$, whereas the right-hand side
interchanges the two possible values $(a,1)$ and $(b,1)$ of $e(c)$.
Equation~\eqref{eq:graph-equivariance-obstruction} is therefore impossible.
\end{proof}

\begin{remark}\label{ex:scope-natural-choice}
Proposition~\ref{ex:graph-choice} concerns naturality under isomorphisms of
the full unstructured input, including automorphisms of the total fibration.
It makes no assertion that a chosen operation cannot be stable under base
substitution alone.  It also permits natural lifting operations on categories
whose morphisms preserve specified lifting structure.  Once the comparison
arrow $e$ is part of the input, the dependent-product construction applies
functorially to that input and has the coherence established above.
Strictification by passage to a split comprehension category is a further
operation; the local universes construction of
\cite{LumsdaineWarren2015} provides a general coherence theorem of that kind
for weakly stable type-theoretic structure.
\end{remark}

\begin{example}[Classifying maps and specified identifications]\label{ex:weak-realignment}
Consider the arrow topos $\E=\mathrm{Set}^{[0\to1]}$.  Write its objects as
maps $S_0\to S_1$, and put
\[
 K=(\{*\}\longrightarrow\{0,1\}),\qquad *\longmapsto0,
 \qquad U=1_{\E},\qquad \widetilde U=K.
\]
Let $\mathscr S$ consist of all families isomorphic to projections
$X\times K\to X$.  This is a pullback-stable class of families classified by
$\pi:K\to1_{\E}$.  Any condition asking only for extension of the bottom
classifying map holds: that map is the unique map to $1_{\E}$.

Take
\[
 M=(\varnothing\longrightarrow\{*\})
 \hookrightarrow X=(\{*\}\longrightarrow\{*\})=1_{\E}.
\]
The restriction of $K\to X$ is $(\varnothing\to\{0,1\})\to M$.
Interchanging $0,1$ gives an automorphism $\theta_M$ of this restricted
family, hence a specified cartesian identification with the pullback of
$\pi$.  It cannot be the restriction of an automorphism of $K$: naturality
with respect to the map $\{*\}\to\{0,1\}$ forces the second component of any
such automorphism to fix $0$, and hence to be the identity.  Thus extension of
bottom classifying maps does not in general imply extension of a prescribed
cartesian identification.

This example concerns categorical families and isolates the strength of
cartesian realignment. Realignment in the sense of a
specified cartesian square, as in Shulman's condition $(2')$
\cite{Shulman2015} and the universe axioms of \cite{GSS2026}, includes the
additional identification data.
\end{example}

\begin{example}[An equivalence-extension witness need not be normalized]
\label{ex:unnormalized-eep}
In simplicial sets, let $k:\varnothing\hookrightarrow\Delta^0$, let
$q:\Delta^0\to\Delta^0$ be the identity, and use the boundary equivalence
$e:\varnothing\to\varnothing$.  Let
$K=N\mathbb J(\{0,1\})$.  The map
\[
 K\longrightarrow\Delta^0
\]
is a weak equivalence between fibrant objects and is itself a Kan fibration.
Its restriction along $k$ is the given boundary equivalence, so it is a valid
equivalence-extension witness.  It is not an isomorphism, since $K$ has two
vertices.  By contrast, dependent-product extension along the empty
subobject gives $\id_{\Delta^0}$, because the relevant right adjoint sends
the terminal object of $\mathrm{sSet}/\varnothing$ to the terminal object
of $\mathrm{sSet}/\Delta^0$.

Normalization is therefore a property of the specified dependent-product construction; an arbitrary equivalence-extension witness need not satisfy it.
\end{example}

\begin{example}[The isomorphism locus in a non-Boolean topos]
\label{ex:sierpinski-locus}
Let $S=\{0,1\}$ have open subsets $\varnothing$, $\{1\}$, and $S$, and work
in $\E=\mathrm{Sh}(S)$.  Write $V\hookrightarrow1$ for the subterminal
corresponding to the open set $\{1\}$.  The three subobjects of $1$ form
the Heyting algebra
\[
 0<V<1,\qquad (V\Rightarrow0)=0.
\]
Indeed every nonempty open subset of $S$ meets $\{1\}$, so the largest open
disjoint from it is empty.

Consider the map $e:0_V\to1_V$ in $\E/V$, and let $k:V\hookrightarrow1$.
For every open $W\subseteq S$, the sections of $\Pi_k0_V$ over $W$ are
the sections of the initial sheaf over $W\cap\{1\}$.  There is one such
section when $W=\varnothing$, and none when $W$ is nonempty.  Hence
\[
 \Pi_k0_V\cong0,
 \qquad
 \IsoLoc_1(\Pi_ke)=0
   =\forall_k\IsoLoc_V(e).
\]
This is a purely categorical instance of the isomorphism-locus formula.
The set-theoretic complement $\{0\}$ is not open and therefore cannot be
the corresponding subterminal locus.  The Heyting implication records
exactly the internal notion of a restriction locus.
\end{example}

\newcommand{\etalchar}[1]{$^{#1}$}


\begin{thebibliography}{CCHM18}

\bibitem[ACC{\etalchar{+}}26]{ACCRS2026}
Steve Awodey, Evan Cavallo, Thierry Coquand, Emily Riehl, and Christian
  Sattler.
\newblock The equivariant model structure on {Cartesian} cubical sets.
\newblock {\em Advances in Mathematics}, 495:110965, 2026.
\newblock Numbered statements are cited from
  \href{https://arxiv.org/abs/2406.18497v3}{arXiv:2406.18497v3}, 20 April 2026.

\bibitem[Awo23]{Awodey2023}
Steve Awodey.
\newblock Cartesian cubical model categories, 2023.
\newblock Version 2, 14 July 2023. \href{https://arxiv.org/abs/2305.00893v2}{arXiv:2305.00893v2}.

\bibitem[Awo26]{Awodey2026}
Steve Awodey.
\newblock {\em Cartesian Cubical Model Categories}, volume 2385 of {\em Lecture
  Notes in Mathematics}.
\newblock Springer, Cham, 2026.
\newblock \url{https://doi.org/10.1007/978-3-032-08730-0}.

\bibitem[CCHM18]{CCHM2018}
Cyril Cohen, Thierry Coquand, Simon Huber, and Anders M{\"o}rtberg.
\newblock Cubical type theory: A constructive interpretation of the univalence
  axiom.
\newblock In Tarmo Uustalu, editor, {\em 21st International Conference on Types
  for Proofs and Programs (TYPES 2015)}, volume~69 of {\em Leibniz
  International Proceedings in Informatics}, pages 5:1--5:34, Dagstuhl,
  Germany, 2018. Schloss Dagstuhl--Leibniz-Zentrum f{\"u}r Informatik.
\newblock \url{https://doi.org/10.4230/LIPIcs.TYPES.2015.5}.

\bibitem[GS17]{GambinoSattler2017}
Nicola Gambino and Christian Sattler.
\newblock The {Frobenius} condition, right properness, and uniform fibrations.
\newblock {\em Journal of Pure and Applied Algebra}, 221(12):3027--3068, 2017.
\newblock \url{https://doi.org/10.1016/j.jpaa.2017.02.013}.

\bibitem[GSS26]{GSS2026}
Daniel Gratzer, Michael Shulman, and Jonathan Sterling.
\newblock Strict universes for {Grothendieck} topoi.
\newblock {\em Theory and Applications of Categories}, 45(30):1227--1279, 2026.
\newblock \url{https://tac.mta.ca/tac/volumes/45/30/45-30abs.html}.

\bibitem[Joh02]{Johnstone2002}
Peter~T. Johnstone.
\newblock {\em Sketches of an Elephant: A Topos Theory Compendium}, volume
  43--44 of {\em Oxford Logic Guides}.
\newblock Oxford University Press, Oxford, 2002.
\newblock Volumes 1 and 2.

\bibitem[LW15]{LumsdaineWarren2015}
Peter~LeFanu Lumsdaine and Michael~A. Warren.
\newblock The local universes model: An overlooked coherence construction for
  dependent type theories.
\newblock {\em ACM Transactions on Computational Logic}, 16(3):23:1--23:31,
  2015.
\newblock \url{https://doi.org/10.1145/2754931}.

\bibitem[Sat17]{Sattler2017}
Christian Sattler.
\newblock The equivalence extension property and model structures, 2017.
\newblock Version 4, 26 August 2017. \href{https://arxiv.org/abs/1704.06911v4}{arXiv:1704.06911v4}.

\bibitem[Shu15]{Shulman2015}
Michael Shulman.
\newblock The univalence axiom for elegant {Reedy} presheaves.
\newblock {\em Homology, Homotopy and Applications}, 17(2):81--106, 2015.
\newblock \url{https://doi.org/10.4310/HHA.2015.v17.n2.a6}.

\end{thebibliography}
\end{document}